\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[includefoot,left=27mm,right=27mm,top=26mm,bottom=26mm,footskip=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{algpseudocode}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{needspace}
\usepackage[section]{placeins}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Rikuya Hamai},
 pdftitle={Finding Tarski fixed points by weighted coordinate selection}}
\definecolor{accent}{RGB}{0,82,92}
\colorlet{hint}{black!60}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\HH}{\mathcal H}
\newcommand{\Lh}{F^-_{\HH}}
\newcommand{\Uh}{F^+_{\HH}}
\newcommand{\Kp}{K^+_{\HH}}
\newcommand{\Km}{K^-_{\HH}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\omega}
\newcommand{\one}{\mathbf 1}
\newcommand{\Node}{\mathsf{Node}}
\newcommand{\Step}{\mathsf{Step}}
\newcommand{\Sign}{\mathsf{Sign}}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\def\runin#1{\par\smallskip\noindent\textbf{#1}\enspace}
\title{Finding Tarski fixed points by weighted coordinate selection}
\author{Rikuya Hamai}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup\centering
  {\LARGE\@title\par}\vspace{.68em}
  {\large\@author\par}\vspace{.19em}
  {\small Department of Information Science and Technology, Kyushu University, Fukuoka, Japan\par}
  {\small\href{mailto:hamai.rikuya.226@s.kyushu-u.ac.jp}{\texttt{hamai.rikuya.226@s.kyushu-u.ac.jp}}\enspace
  \href{https://orcid.org/0009-0006-9575-3911}{ORCID 0009-0006-9575-3911}\par}
  \endgroup\vspace{.42em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Given oracle access to a monotone map $f:[n]^k\to[n]^k$, we find a fixed
point deterministically in $k^{O(1)}(1+\log n)^{O(\log(k+1))}$ queries
and within the same bound on running time. Each query returns the whole
vector $f(x)$. Previous bounds for $n,k\ge3$ include $O(5^k(\log n)^{\lceil\log k\rceil})$
queries and $(\log n)^{O(\log^2 k)}$ time.
For $n=2^k$, our upper bound and a lower bound of Li, Ma, Yang,
and Zhao yield $2^{\Theta((\log k)^2)}$ for both deterministic and
bounded-error quantum query complexity. We use the sign rules of
Chen, Gao, Li, and Yannakakis with a constant failure rate. The algorithm
selects coordinates by weighted majority and returns a coordinatewise
median at a leaf. If the answers fail to certify the required bounds, we
can follow a single path down the recursion tree. On this path we charge
exceptions to a second set of weights. After $O(\log(k+1))$ levels,
fewer than half the selections of each coordinate can be exceptions,
which contradicts the choice of the median. For each fixed $0<\alpha<1$,
the minimum number of scalar predictions needed to guarantee a
failure fraction at most $\alpha$ is
$\Theta_\alpha((1+\log n)^{1+\lfloor\log_2(1/\alpha)\rfloor})$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write $[n]=\{1,\ldots,n\}$ and order $[n]^k$ coordinatewise.
A map $f:[n]^k\to[n]^k$ is monotone if $x\le y$ implies $f(x)\le f(y)$.
A query at $x$ reveals all $k$ coordinates of $f(x)$. We want to find
one point $x$ with $f(x)=x$. Such a point exists by Tarski's theorem
\cite[Theorem~1]{Tarski}. Indeed, iterating $f$ from the bottom of the
grid gives an increasing sequence with at most $k(n-1)$ strict steps.
How much can we save when $n$ is large and the dimension $k$ also varies?

All logarithms are to base two unless indicated otherwise. We count
one unit per query and charge bit operations for the remaining work.

\begin{theorem}\label{thm:main}
For all positive integers $n,k$, a deterministic algorithm finds a fixed
point of any monotone map $f:[n]^k\to[n]^k$ using
\[
             k^{O(1)}(1+\log n)^{O(\log(k+1))}
\]
queries. The same bound holds for the running time. All constants are absolute.
\end{theorem}

\runin{The dependence on dimension.}
Chen, Gao, Li, Rubinstein and Yannakakis \cite[Theorem~2]{CGLRY}
give a deterministic algorithm for $k\ge3$ using
\[
 O\bigl(5^k(\log n)^{d(k)}\bigr)\quad\text{queries},\qquad
 d(k)=1+\ceil{\log((k+2)/3)}\le\ceil{\log k}.
\]
This is a query bound. Their model allows arbitrary computation
between queries. For $n,k\ge3$,
Chen, Gao, Li and Yannakakis \cite[Theorem~1]{CGLY} bound both queries
and time by $(\log n)^{O(\log^2 k)}$ and ask whether the exponent can
be reduced to order $\log k$. Theorem~\ref{thm:main} achieves this
with a polynomial factor in $k$.

The two query bounds have different strengths. For fixed $k\ge3$,
$d(k)$ is smaller than the explicit exponent $29\log k+12$ in
Corollary~\ref{cor:29}. For example, at $k=9$ the earlier exponent
is only $3$. Along $n=2^k$ our bound grows as
$2^{O((\log k)^2)}$, while the earlier expression already has a
factor $5^k$. These comparisons concern upper bounds. They do not
order the actual query counts of the two algorithms.

\Needspace{6\baselineskip}
\runin{From slices to query histories.}
For fixed $k$, recursive binary search on one coordinate at a time
gives an $O_k((\log n)^k)$ bound \cite[Algorithm~3.2]{DQY}.
Fearnley, P\'alv\"olgyi and Savani \cite[Theorem~15]{FPS} proved
that the deterministic query complexity in dimension three is $\Theta(\log^2 n)$. Chen and Li
\cite[Theorem~1]{CL} gave an $O_k((\log n)^{\ceil{(k+1)/2}})$ bound.
Chen, Li and Yannakakis \cite[Theorem~3]{CLY23} showed that promising
a unique fixed point leaves deterministic query complexity unchanged.
Their method keeps track of the information revealed by the queries.
They later obtained $O(\log^2 n)$ queries in dimension four
\cite[Theorem~1]{CLY}. We use the information in a query history to
certify two inequalities on the full box, without a uniqueness promise.

\runin{Lower bounds.}
Etessami, Papadimitriou, Rubinstein and Yannakakis
\cite[Theorem~4.1]{EPRY} proved a randomized lower bound of
$\Omega(\log^2 n)$ in dimension two. Br\^anzei, Phillips and Recker
\cite[Theorem~1]{BPR} obtained $\Omega(k\log^2 n/\log k)$
expected queries for $n,k\ge2$ and success probability at least $9/10$.

Liu and Wang \cite[Theorems~1.1 and~1.3]{LW} amplify deterministic
lower bounds from $k$ to $4k+1$ dimensions, obtaining
$\Omega(\log^3 n)$ in dimension nine even for a unique fixed point.
For each fixed $k\ge2$, Z\'olomy \cite[Theorem~1]{Zolomy} proved
a deterministic lower bound of
$\Omega_k((\log n)^{2+\floor{\log_3(k/2)}})$.
A preprint contributed by Tanaka \cite[Theorem~1.3]{Tanaka} reports
the same exponent for expected queries by randomized algorithms with
finite support and success probability at least $1/2$.
Thus our exponent has the right order in $k$, with the optimal
leading constant still undetermined by these bounds.

For zero-error randomized algorithms, Chen et al.~\cite[Theorem~3]{CGLRY}
give a worst-case expected lower bound of $(\log n/\operatorname{polylog} k)^{\Omega(\log k)}$.
For any fixed $0\le\varepsilon<1/2$, Li, Ma, Yang and Zhao
\cite[Corollaries~5.1 and~5.2]{LMYZ} prove that even quantum algorithms
with error at most $\varepsilon$ need $(\log n)^{\Omega(\log k)}$ queries
for each fixed $k\ge2$ and $\Omega(k\log^2 n)$ for all $k\ge4$, $n\ge2$.

\runin{Optimality at exponential width.}
Fix $\ell>0$ and take $n=\ceil{2^{\ell k}}$. For the same error
bound, the quantum query lower bound of Li et al.~\cite[Corollary~5.4]{LMYZ} becomes
\[
   (k/\log k)^{\Omega(\log k)} = 2^{\Omega((\log k)^2)},
\]
since $\log(k/\log k)\sim\log k$. Here $\log n=\Theta(k)$, so
Theorem~\ref{thm:main} gives $2^{O((\log k)^2)}$ deterministic queries.
A quantum algorithm can follow the same decision tree. Thus both
query complexities are $2^{\Theta((\log k)^2)}$ as $k\to\infty$,
in particular for $n=2^k$.

\runin{Circuit inputs.}
Batziou, Fearnley, Hollender and Savani \cite[Definition~3]{BFHS}
consider a rectangular grid and a Boolean circuit for a self-map $f$.
The task is to find a fixed point or a violation of monotonicity.
Write the grid as $\prod_{i=1}^k[n_i]$ after shifting origins.
For $n=\max_i n_i$, define $F=f\circ c$ on $[n]^k$ by
$c_i(x)=\min\{x_i,n_i\}$. Every fixed point of $F$ lies in the
original grid and is fixed by $f$. Clipping a violating pair for $F$
gives one for $f$. In particular, if $f$ is monotone then so is $F$.
For an input of $M$ bits, $k,\log n=O(M)$ and each circuit evaluation
costs $\operatorname{poly}(M)$, so Theorem~\ref{thm:main} gives time $M^{O(\log M)}$.

The same time bound holds without the promise
\cite[Lemma~33 and Corollary~34]{CLY23}. Check each answer against all
earlier ones, also querying and checking the proposed output. Return
the first violating pair found. Each consistent prefix extends to a
monotone map, so the computation up to the next query respects the
original time and query bounds. If all checks pass, a monotone
completion yields the same run and fixes the output. The last
answer shows that $F$ fixes it too. For $Q$ queries including the
final check, comparisons cost $O(Q^2 k(1+\log n))$ bit operations,
still within $M^{O(\log M)}$.

Under the repeated squaring and strong Fiat--Shamir assumptions in
\cite[Table~1, first row, and Corollary~K.5]{BFHS}, no $M^{o(\log M)}$-time
algorithm exists even for monotone inputs. The reduction
in \cite[Theorem~3.1]{BFHS} constructs only monotone instances.

\runin{Why allow exceptions?}
In the recursion of \cite[Section~2]{CGLY}, one fixes about half of the
long coordinates and finds a fixed point on the remaining slice. Each
fixed coordinate predicts a direction in which a later value will lie.
The proof uses a time when all the chosen coordinates predict correctly
in the same direction. A failure rate of $1/(2k)$ per coordinate makes
the union bound work, at the cost of a long sequence at each level.

Even a single incorrect coordinate can affect all the others.
On $[3]^k$ with $k\ge2$, set $f(x)=(1,x_1,\ldots,x_1)$.
At $x=(2,\ldots,2)$ only the first coordinate violates $x\le f(x)$.
Changing it to $1$ makes the other $k-1$ inequalities fail.
Consequently a repair argument cannot bound the number of newly
violated coordinates by a constant times the original number.

\runin{Proof idea.}
We use all query-answer pairs in the current box to bound the unknown
map from below and above. We ask the recursion to return a point
at least as large as the least fixed point of the upper map and at
most as large as the greatest fixed point of the lower map. These bounds let us shorten at least half the long
sides at once (Section~\ref{sec:box}). The recursion retains all $k$
coordinates. It discounts a coordinate whenever that coordinate is
selected on the path to the current node (Section~\ref{sec:algorithm}).

Suppose one of the two bounds fails. We assign an integer rank to
each point so that every query with a positive-rank answer has an
input of strictly higher rank. We can then trace the failure to one
child. In this argument we allow a small total weight of exceptions
and double their weights. The algorithm never has to find these
exceptions. At a leaf, the two weight estimates force the median in
each coordinate to have rank below the rank of the returned point.
Since the rank of a point is the maximum of its coordinate ranks,
this is impossible (Section~\ref{sec:path}).

Section~\ref{sec:refine} gives an explicit query bound.
Appendix~\ref{sec:sign} proves the scalar prediction estimate and
determines the optimal degree in $\log n$ for each fixed failure
fraction (Proposition~\ref{prop:sharp}).
Appendix~\ref{sec:anchors} gives a second proof using conditional fixed
points, which also justifies the shortcuts tested in Appendix~\ref{sec:tests}.

\section{What the transcript must certify}\label{sec:box}

For $a\le b$, write $[a,b]$ for the set of grid points between $a$ and $b$.
We keep a box $B=[a,b]$ with
\begin{equation}\label{eq:invariant}
                     a\le f(a),\qquad f(b)\le b.
\end{equation}
By monotonicity $f(B)\subseteq B$. Joins $\vee$ and meets $\wedge$
are coordinatewise maxima and minima. A transcript $\HH$ in $B$ is a
finite set of pairs $(v,w)$ with $v\in B$ and $w=f(v)$.
For $x\in B$, put
\begin{equation}\label{eq:envelopes}
 \Lh(x)=a\vee\bigvee_{\substack{(v,w)\in\HH\\v\le x}}w,\qquad
 \Uh(x)=b\wedge\bigwedge_{\substack{(v,w)\in\HH\\x\le v}}w.
\end{equation}
An empty join gives $a$ and an empty meet gives $b$. Increasing $x$
adds terms to the join and removes terms from the meet. Hence both
maps are monotone. They agree with $f$ at queried points and satisfy
$\Lh\le f\le\Uh$ throughout $B$.

Let $P$ be the greatest fixed point of $\Lh$ and $D$ the least fixed
point of $\Uh$. Iterating the first map from $b$ gives a decreasing
sequence above every fixed point, so its limit is $P$. Iterating the
second from $a$ gives $D$. Thus
\begin{equation}\label{eq:ends}
                    P\le f(P),\qquad f(D)\le D .
\end{equation}

Query-answer sets and the extremal points they certify on slices were
used in \cite[Section~2.3, Lemmas 2 and 3]{CGLRY}. Under the uniqueness
promise there, the postfixed lower bound lies below the prefixed upper
bound. Here we impose no uniqueness promise. We seek a transcript
for which the two points occur in the \emph{reverse} order, $D\le P$.
For the empty transcript they are $b$ and $a$, respectively.
Figure~\ref{fig:box} shows why a point between them need not be fixed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.5mm,y=3.5mm,line width=.54pt,font=\small]
\foreach \shift in {0,20}{
  \begin{scope}[shift={(\shift,0)}]
    \draw[hint] (1,1) rectangle (13,13);
    \foreach \i in {2,...,12}{
      \draw[hint,line width=.4pt] (\i,1)--(\i,.81) (1,\i)--(.81,\i);
    }
    \draw[densely dashed,hint] (1,7)--(7,7)--(7,1);
    \fill (7,7) circle (1.45pt) node[above right,inner sep=2pt] {$q$};
    \node[below left,inner sep=1.8pt] at (1,1) {$a$};
    \node[above right,inner sep=1.8pt] at (13,13) {$b$};
  \end{scope}
}
\fill[accent!11] (2,2) rectangle (10,4);
\draw[accent,line width=.82pt] (2,2) rectangle (10,4);
\fill (2,2) circle (1.65pt);
\node[anchor=east,inner sep=1pt] at (.63,2.65) {$D$};
\draw[thin] (.48,2.54)--(1.82,2.06);
\fill (10,4) circle (1.65pt) node[right,inner sep=2pt] {$P$};
\draw[fill=white,line width=.76pt] (5,3) circle (2pt);
\node[above,inner sep=1pt] at (5,4.42) {$z$};
\draw[thin] (5,3.31)--(5,4.42);
\draw[-{Stealth[length=1.7mm]},line width=.65pt] (4.67,2.89)--(2.27,2.09);
\node at (7,10.5) {$f(z)=D\ne z$};
\fill[black!23] (21,1) rectangle (22,2);
\draw[line width=.78pt] (21,1) rectangle (22,2);
\fill (22,2) circle (1.56pt) node[above right,inner sep=1.4pt] {$D$};
\fill[pattern=north east lines,pattern color=accent!70] (30,4) rectangle (33,13);
\draw[accent,line width=.92pt] (30,4) rectangle (33,13);
\fill (30,4) circle (1.65pt) node[below left,inner sep=1.4pt] {$P$};
\draw[thin] (30,13.4)--(30,14.98) (33,13.4)--(33,14.98);
\draw[thin] (30,14.68)--(33,14.68) node[midway,above,inner sep=1pt] {$4$};
\draw[thin] (33.6,4)--(35.1,4) (34.7,13)--(35.1,13);
\draw[thin] (34.9,4)--(34.9,13) node[midway,right,inner sep=2pt] {$10$};
\node at (25.4,10.5) {$[a,D],\ [P,b]$};
\node at (7,-1.1) {The interval $[D,P]$};
\node at (27,-1.1) {Two possible subboxes};
\end{tikzpicture}
\caption{On $[13]^2$, let $f(x)=D=(2,2)$ if $x_1\le6$ and
$f(x)=P=(10,4)$ otherwise. Querying $D$ and $P$ gives the indicated
extremal points. The point $z=(5,3)$ lies between them.
On the right both the small solid box $[a,D]$ and the hatched box
$[P,b]$ preserve \eqref{eq:invariant}. The latter has side lengths
$4$ and $10$, counting both endpoints.}
\label{fig:box}
\end{figure}
\FloatBarrier

Set $L=1+\ceil{\log n}$. The procedure in the next lemma is given in Section~\ref{sec:algorithm} and proved correct in Section~\ref{sec:path}.
\begin{lemma}[One box]\label{lem:box}
In any box satisfying \eqref{eq:invariant}, there is a deterministic
procedure producing a transcript $\HH$ and a point $z$ such that
\begin{equation}\label{eq:cross}
                              D\le z\le P
\end{equation}
using at most $2C^J$ queries, where
\begin{equation}\label{eq:bounds}
 C=(32L+1)((8000L)^7+1),\qquad
 J=\ceil{\log_{1024/867}(2k^3)} .
\end{equation}
The work apart from those queries is polynomial in $C^J,k,L$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:box}]
We use \eqref{eq:cross} to shorten at least half the long sides, then
bound the number of repetitions by a sum of logarithms.
Start with $B=[n]^k$. Call side $i$ long if $\ell_i=b_i-a_i+1\ge3$.
While $m>0$ sides are long, apply Lemma~\ref{lem:box} with an empty
initial transcript. Compute $P,D$ from the resulting transcript.
For $q=\floor{(a+b)/2}$, if at least half of the long sides have
$P_i\ge q_i$, replace $a$ by $P$. Otherwise, more than half have
$D_i\le P_i<q_i$ and we replace $b$ by $D$. In each case
\eqref{eq:ends} preserves \eqref{eq:invariant}.
For at least $\ceil{m/2}$ long sides, the new length satisfies
\[
 \ell'_i\le\floor{\ell_i/2}+1\le3\ell_i/4.
\]
For the lower-end update the longest retained side starts at $q_i$,
and for the upper-end update the retained side ends before $q_i$.
This gives the first inequality. The second holds directly for
$\ell_i=3$, and follows from
$1\le\ell_i/4$ for $\ell_i\ge4$.

Start a period with $M$ long sides and end it when at most $M/2$
remain. Sum the logarithms of the lengths of the original $M$ sides,
even after some become short. The sum is initially at most $M\log n$,
remains nonnegative and decreases by at least
$(M/4)\log(4/3)$ at each call in the period, since more than
$M/2$ sides are still long just before the call. There are at most
$\ceil{\log(k+1)}$ periods, so the total number of calls is at most
\[
 H=\ceil{\log(k+1)}\ceil{4L/\log(4/3)}.
\]
Once no side is long, iterate $f$ from $a$. Each coordinate increases
at most once, so $k+1$ queries suffice including the final equality test.
For $n=1$ we may return the only point immediately. For $n=2$ no call
to the lemma is needed. In all cases
\begin{equation}\label{eq:total}
 Q(k,n)\le k+1+2HC^J.
\end{equation}
Here $C=O(L^8)$ and $J=O(\log(k+1))$, so raising the absolute
constant in $C$ to the power $J$ costs only a polynomial in $k$.
For a transcript with $s$ query records, the contributing set
in \eqref{eq:envelopes} shrinks by inclusion in the iteration for $P$.
If this set stays unchanged in two consecutive evaluations, the
outputs coincide. Hence at most $s+2$ scans suffice. The set for $D$
also shrinks, since its argument increases. Computing both points
costs $O((s+1)^2 kL)$ bit operations by sequential scans. The running
time follows from the last assertion of Lemma~\ref{lem:box}.
\end{proof}

\runin{An alternative that halves the total width.}
There is also a direct reduction to a singleton. Let
$\Phi([a,b])=\sum_i(b_i-a_i)$, counting unit steps instead of points.
Both $[a,D]$ and $[P,b]$ satisfy \eqref{eq:invariant}. Their total
widths satisfy the exact identity
\begin{equation}\label{eq:width}
 \Phi([a,D])+\Phi([P,b])
   =\Phi([a,b])-\sum_i(P_i-D_i)\le\Phi([a,b]).
\end{equation}
Keep the box with smaller total width, choosing $[P,b]$ in a tie.
In Figure~\ref{fig:box} the rule based on long sides has $P_1\ge q_1=7$ and keeps $[P,b]$
of width $12$, whereas the width rule keeps $[a,D]$ of width $2$.
After $j$ calls we have $\Phi\le k(n-1)2^{-j}$. Thus
\begin{equation}\label{eq:width-cost}
 B_*=\ceil{\log(k(n-1)+1)},\qquad Q_{\mathrm{width}}(k,n)\le 2B_* C^J .
\end{equation}
Indeed, after at most $B_*$ calls the nonnegative integer $\Phi$
is less than one. Then $a=b$, and \eqref{eq:invariant} gives
$f(a)=a$ without another query. This also applies at $n=1$ with
$B_*=0$. This rule takes $O(1+\log k+\log n)$ calls to the box
procedure. The first rule gives the additional per-call guarantee
on the number of long sides shortened.

\section{The recursive procedure}\label{sec:algorithm}

Throughout one call of Lemma~\ref{lem:box} we use the same $B$ and the
same oracle. All nodes share the transcript. The only information passed
down an edge is a point, a subset of coordinates and a sign label.

\runin{Predictions on one coordinate.}
A sign rule \cite[Definition~2]{CGLY} reads $z_1,\ldots,z_{T+1}\in[n]$.
It predicts $\sigma_t\in\{+,-\}$ from the prefix through $z_t$, for
$1\le t\le T$. A $+$ prediction asks that some later term be at least
$z_t$, and a $-$ prediction asks that some later term be at most $z_t$.
Precisely, it fails if
\begin{equation}\label{eq:loss}
 \left(\sigma_t=+\ \text{and}\ z_t>\max_{t<s\le T+1}z_s\right)
 \quad\text{or}\quad
 \left(\sigma_t=-\ \text{and}\ z_t<\min_{t<s\le T+1}z_s\right).
\end{equation}
Repeating a value witnesses success for either sign. The next bound
holds for \emph{every} sequence, including one generated in response to
earlier predictions.

\begin{lemma}[Constant failure rate]\label{lem:scalar}
For $T=(8000L)^7$ there is a deterministic sign rule that fails at
most $T/32$ times on every sequence in $[n]^{T+1}$ and runs in time
polynomial in $L,T$.
\end{lemma}

For $n\ge3$ the existence of such a rule with $T=L^{O(1)}$ follows
by setting the precision parameter in \cite[Lemma~2]{CGLY} to $16$,
regardless of our dimension. Jung \cite[Section~3]{Jung} studies the numerical effect of the
step size and discusses a possible limitation of the analysis based on
simultaneous success. Our proof uses a fixed precision. Appendix~\ref{sec:sign}
gives a direct construction for the displayed length. We use $\Sign$ for
this rule, with a fresh copy for each coordinate in each phase.

\runin{Selections on a path.}
Write $\pi$ for the list of edge labels on a path from the root.
A label is $(x,S,\tau)$, with $x\in B$, $S\subseteq[k]$ and
$\tau\in\{0,+,-\}$. The label $0$ designates the first transition of a
phase. Let $m_i=m_i(\pi)$ count the labels with $i\in S$. The weight
of coordinate $i$ at this node is $Z_i=2^{-m_i}$. For a weight vector
$W$ write $W(A)=\sum_{i\in A}W_i$. We always choose $S$ with
\begin{equation}\label{eq:select}
                         Z(S)\ge Z([k])/2 .
\end{equation}
In particular, $Z$ stays fixed through all phases at the same node.
On each edge, only the child sees the weights on $S$ halved. Siblings do not
inherit one another's selections.

\runin{One transition.}
Append one label to the path and call one child. Query $f$ at the
returned point $v$, record the answer, and pass that answer to the
parent's trajectory. Thus a call to $\Step_\pi$ executes
\begin{equation}\label{eq:step}
 v\gets\Node(\pi\mathbin{\|}(x,S,\tau)),\quad
 w\gets f(v),\quad \HH\gets\HH\cup\{(v,w)\},\quad
 \Step_\pi(x,S,\tau)=w .
\end{equation}
The parent uses its original $\pi$ again in the next transition.

\runin{Leaves and internal nodes.}
At depth $J$ collect, for each $i$, the list of $x_i$ from the labels
selecting $i$. Return the $\ceil{m_i/2}$-th smallest entry in each
list, counting repetitions. To see that the lists are nonempty,
observe from \eqref{eq:select} that $Z([k])$ contracts by a factor at
most $3/4$ on every edge. Hence $2^{-m_i}\le k(3/4)^J\le k^3(867/1024)^J\le1/2$.

An internal node starts with $l=a$ and $r=b$. It runs $N=32L+1$
phases. Each phase produces a point $y$ and a sign. The join of the
positive endpoints accumulates in $l$ and the meet of the negative
ones in $r$. The vectors can cross. Their midpoint is still in $B$
and we still round down in every coordinate. Only the outer procedure
in Section~\ref{sec:box} changes $B$.

For example, suppose the votes at each of three successive edges on a
path are $(+,+,-)$. Initially $Z=(1,1,1)$. Selecting the first two
coordinates gives $Z=(1/2,1/2,1)$ at the child, where the tie goes to
$+$. At the next node $Z=(1/4,1/4,1)$, so the third coordinate wins
by itself. Each of these votes takes place at a different node.

\runin{Reading Algorithm~1.}
Follow one internal node for one phase. It starts with a midpoint
$q$. That point goes on an edge label. The oracle is queried at the
point $v$ returned by the child, which may be far from $q$. Its answer
$x^1=f(v)$ starts $k$ scalar histories. From then on, every coordinate
predicts a sign from its own history, and the weighted vote selects
the coordinates whose current values will count on the next edge.
This choice determines which lists gain an entry at every leaf below
that edge. It does not restrict the domain of the child. A single
child returns a full vector, so its answer extends \emph{all} $k$
histories, including those of the losing side.

Figure~\ref{fig:votes} shows how signs pass through the three votes.
The last two votes use equal weights. The $T$ winning signs decide
whether the endpoint $y$ contributes to the join $l$ or to the meet
$r$. The initial transition has no vote. Each new phase keeps the two
accumulators and the count of positive phases, and starts fresh
prediction histories. Finally, the $N$ phase signs decide which
accumulator to return. 

At the root we use the transcript to compute $D$ and $P$.
The root return is a witness for $D\le P$. The next box can be chosen
from $D$ and $P$ alone.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.68pt,
  ballot/.style={draw=accent,fill=accent!7,minimum width=37mm,
    minimum height=11mm,align=center,inner sep=2pt},
  result/.style={align=center,inner sep=1pt}]
  \node[ballot] (A) at (0,0) {$k$ coordinates\\[-1pt]weight $Z_i$};
  \node[ballot] (B) at (5.32,0) {$T$ signed transitions\\[-1pt]one vote each};
  \node[ballot] (C) at (10.64,0) {$N$ phases\\[-1pt]one vote each};
  \draw[-{Stealth[length=1.9mm]}] (A.east)--(B.west) node[midway,above] {$\tau_t$};
  \draw[-{Stealth[length=1.9mm]}] (B.east)--(C.west) node[midway,above] {$+/-$};
  \foreach \p in {A,B,C}{
    \draw[-{Stealth[length=1.7mm]}] (\p.south)--++(0,-.41);
  }
  \node[result] at (0,-1.42) {select\\[-1pt]$S_t=\{i:\sigma_{ti}=\tau_t\}$};
  \node[result] at (5.32,-1.42) {$+\ \Rightarrow\ l\gets l\vee y$\\[-1pt]$-\ \Rightarrow\ r\gets r\wedge y$};
  \node[result] at (10.64,-1.42) {$+\ \Rightarrow\ \text{return}\ l$\\[-1pt]$-\ \Rightarrow\ \text{return}\ r$};
\end{tikzpicture}
\caption{The votes at one internal node. The horizontal arrows pass the
winning signs to the next vote. The initial transition is excluded.
Ties go to $+$ in the first two votes. The last vote has odd size.}
\label{fig:votes}
\end{figure}
\FloatBarrier

The algorithm executes every transition. The proof will trace a path
in the completed tree, going from a putative violation
at the root to one of its children and then on to a leaf. Finding
this path costs no oracle calls. The distinction matters for the
bound in Lemma~\ref{lem:box}. Each node pays for $N(T+1)$ children,
even though only one child enters the contradiction. Making a separate
call per coordinate at every transition would introduce a factor
$k^J$ at depth $J$.

\runin{The first two queries.}
Consider the constant map $f(x)=(1,5)$ on $[5]^2$, with no shortcuts.
Here $J=17$. Every edge to the first leaf selects both coordinates
at $(3,3)$, so the leaf returns $(3,3)$. Its parent obtains
$x^1=(1,5)$. The initial predictions are $+,-$, and the two weights
are equal. Hence the next edge selects only coordinate one at value
$1$. The first sixteen edges on this path contributed $3$ to each list.
The next leaf again returns $(3,3)$, so the second query repeats the
first. This single distinct answer leaves $P=(1,1)$ and $D=(5,5)$.
Indeed, the two envelope iterations both pass through $(1,5)$ and
then go to opposite corners.

\begin{center}
\begin{minipage}{.988\linewidth}
\small
\hrule\smallskip
\noindent\textbf{Algorithm 1}\quad $\Node(\pi)$\hfill The initial path is empty.
\smallskip\hrule\smallskip
\begin{algorithmic}[1]
\If{$|\pi|=J$}
  \State \Return the coordinatewise lower median of the selected values
\EndIf
\State $Z_i\gets 2^{-m_i(\pi)}$ $(i\in[k])$, \quad $l\gets a$, \quad $r\gets b$, \quad $c\gets0$
\For{$s=1,\ldots,N$}
  \State $x^0\gets q\gets\floor{(l+r)/2}$, \quad $S_0\gets[k]$, \quad $\tau_0\gets0$
  \State $x^1\gets\Step_\pi(x^0,S_0,\tau_0)$
  \For{$t=1,\ldots,T$}
    \State $\sigma_{ti}\gets\Sign(x_i^1,\ldots,x_i^t)$ \quad $(i\in[k])$
    \State $\tau_t\gets\arg\max_{\tau\in\{+,-\}}Z(\{i:\sigma_{ti}=\tau\})$ \quad (ties to $+$)
    \State $S_t\gets\{i:\sigma_{ti}=\tau_t\}$
    \State $x^{t+1}\gets\Step_\pi(x^t,S_t,\tau_t)$
  \EndFor
  \State $y\gets x^{T+1}$
  \If{$|\{t\in[T]:\tau_t=+\}|\ge T/2$}
    \State $l\gets l\vee y$, \quad $c\gets c+1$ \Comment{positive phase}
  \Else
    \State $r\gets r\wedge y$ \Comment{negative phase}
  \EndIf
\EndFor
\If{$c>N/2$}
  \State \Return $l$
\Else
  \State \Return $r$
\EndIf
\end{algorithmic}
\smallskip\hrule
\end{minipage}
\end{center}

\section{Tracing a violation to a leaf}\label{sec:path}

Fix a completed execution in $B$. To prove \eqref{eq:cross}, we first
express a failure of either inequality by a single integer-valued
function. We choose this function once, after all queries in the box
have been made. The same function then works at every node on the path.

\runin{Why one child can suffice.}
Consider a prediction sequence in isolation. Suppose both coordinates
predict $+$ at $(3,3)$ and the remaining terms are $(5,1)$ and $(1,5)$. Both predictions succeed.
Neither later point dominates $(3,3)$. To use the two successes
together, compare ranks instead of points. On $[7]^2$ take
\[
 R(u,v)=\max\{u-1,\max\{v-2,0\}\}.
\]
The later ranks are $4$ and $3$. The witness for coordinate two is
$(1,5)$. At prediction time this coordinate has rank $1$, so
$1\le R(1,5)=3\le R(5,1)=4$. Thus $(5,1)$ supplies a rank bound
even for the coordinate whose prediction it does not witness.

In general, take the transition \emph{into} a point of maximum rank in
the remaining sequence. If this point is the first term, the
individual witnesses bound the ranks of all successful selections.
Otherwise the starting point is already in the
sequence over which we maximized. Then every coordinate there obeys
the bound. Either way, the child that produced the maximizing answer
is the only child we have to follow. The next two lemmas explain
which ranks work for the actual oracle and how to choose the sequence
so that its maximum is high enough.

\subsection{Ranks for a transcript}

Put $h_B=\sum_i(b_i-a_i)$ and $[u]_+=\max\{u,0\}$. A rank of sign
$\eta\in\{+,-\}$ has the form
\[
 R(x)=\max_i R_i(x_i),\qquad
 R_i:[a_i,b_i]\longrightarrow\{0,\ldots,h_B\}.
\]
For sign $+$ the functions $R_i$ are nondecreasing with $R_i(a_i)=0$.
For sign $-$ they are nonincreasing with $R_i(b_i)=0$. We write $p$
and $d$ for ranks of signs $+$ and $-$, respectively. A rank is
compatible with $\HH$ if
\begin{equation}\label{eq:rankineq}
               R(w)\le[R(v)-1]_+\qquad ((v,w)\in\HH).
\end{equation}

To follow a violation down the tree, we will need a compatible $R$
with $R(z)>0$. The next lemma supplies one whenever a bound fails.
\begin{lemma}\label{lem:rankcheck}
For every $z\in B$,
\begin{align*}
 z\le P &\iff p(z)=0\quad\text{for every compatible $p$},\\
 D\le z &\iff d(z)=0\quad\text{for every compatible $d$}.
\end{align*}
\end{lemma}
\begin{proof}
For sign $+$, we show that every compatible rank vanishes on $[a,P]$
and construct one that vanishes exactly there. Since $p(x\vee x')=\max\{p(x),p(x')\}$, taking the join over $v\le x$
in \eqref{eq:rankineq} yields $p(\Lh(x))\le[p(x)-1]_+$. At $x=P$
this forces $p(P)=0$. Monotonicity gives $p(z)=0$ for $z\le P$.

For the converse, take $b^0=b$ and $b^{j+1}=\Lh(b^j)$, and let
$s\le h_B$ be the first index with $b^s=P$. Set
\[
 p_i(t)=s-\max\{j\in\{0,\ldots,s\}:t\le b_i^j\}.
\]
These are nondecreasing and vanish at $a_i$. For $0\le j\le s$ we have
$p(x)\le s-j$ exactly when $x\le b^j$. Given $(v,w)\in\HH$, take
$j=s-p(v)$. Then $v\le b^j$, so $w\le b^{\min\{j+1,s\}}$.
This proves compatibility even at $j=s$. Its zero set is exactly
$[a,P]$.

For $d$, the identity is $d(x\wedge x')=\max\{d(x),d(x')\}$, giving
$d(\Uh(x))\le[d(x)-1]_+$ and hence $d(D)=0$. Iterate
$a^0=a$, $a^{j+1}=\Uh(a^j)$ up to the first $a^s=D$. Taking
$d_i(t)=s-\max\{0\le j\le s:t\ge a_i^j\}$ gives $d(x)\le s-j$
exactly when $x\ge a^j$. Now $v\ge a^j$ implies $w\ge a^{\min\{j+1,s\}}$.
The resulting rank is compatible and vanishes exactly on $[D,b]$.
Both constructions include $s=0$.
\end{proof}

For example, query the four corners $b^j$ listed in
Figure~\ref{fig:rank}, with answer $b^{\min\{j+1,3\}}$. This is
consistent with a monotone map, namely the lower envelope of the
four pairs. Each box $[a,b^j]$ is a sublevel set of the rank.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.385\linewidth}
\centering
\begin{tikzpicture}[x=4.45mm,y=4.45mm,font=\small,line width=.62pt]
  \foreach \u/\v/\s in {10/10/5,8/7/12,5/6/21,3/3/31}{
    \fill[accent!\s] (1,1) rectangle (\u,\v);
    \draw (1,1) rectangle (\u,\v);
  }
  \foreach \n in {1,...,10}{
    \draw[line width=.43pt] (\n,1)--(\n,.77) (1,\n)--(.77,\n);
  }
  \foreach \u/\v/\j in {10/10/0,8/7/1,5/6/2,3/3/3}{
    \fill (\u,\v) circle (1.68pt) node[right,inner sep=2pt] {$b^{\j}$};
  }
  \draw[densely dashed] (1,5)--(7,5)--(7,1);
  \draw[fill=white,line width=.9pt] (7,5) circle (2.25pt);
  \node[above right,inner sep=2.5pt] at (7,5) {$z$};
  \node[below left,inner sep=2.7pt] at (1,1) {$a$};
  \node[below,inner sep=1pt] at (7,.79) {$7$};
  \node[left,inner sep=1pt] at (.79,5) {$5$};
\end{tikzpicture}
\end{minipage}%
\begin{minipage}[c]{.59\linewidth}
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ccccc@{}}
\toprule
$j$ & $b^j$ & $r=3-j$ & $p_1^{-1}(r)$ & $p_2^{-1}(r)$\\
\midrule
0 & $(10,10)$ & 3 & $[9,10]$ & $[8,10]$\\
1 & $(8,7)$ & 2 & $[6,8]$ & $\{7\}$\\
2 & $(5,6)$ & 1 & $[4,5]$ & $[4,6]$\\
3 & $(3,3)$ & 0 & $[1,3]$ & $[1,3]$\\
\bottomrule
\end{tabular}
\par\smallskip
$p(7,5)=\max\{2,1\}=2$
\end{minipage}
\caption{A descending iteration in $[10]^2$. The point $z=(7,5)$
is still in the box with corner $b^1$ but is outside the one with
corner $b^2$. Its first coordinate determines its rank. The last two
columns list the values of each coordinate at rank $r$.}
\label{fig:rank}
\end{figure}
\FloatBarrier

\subsection{Finding one child}

Within a phase let $v^j$ be the child return in transition $j$, so
$f(v^j)=x^{j+1}$. We need a child whose rank is higher than the
parent's. We also need to control the ranks of the values $x_i^j$ that
the edge contributes to the leaf. For the latter purpose we allow an
exception set of small weight under an \emph{arbitrary} vector $\wt$.

\begin{lemma}[One edge]\label{lem:lift}
Let an internal node return $z$. Fix a compatible rank $R$ of sign
$\eta$ with $R(z)>0$, and any $\wt\in\mathbb R_{>0}^k$. In some phase
there exist a transition $0\le j\le T$ and $E\subseteq S_j$ such that
\begin{align}
  \wt(E)&\le\eps\wt([k]),\qquad
  \tau_j\notin\{0,\eta\}\ \Longrightarrow\ E=\varnothing,\qquad \eps=1/16,
        \label{eq:admissible}\\
  R(v^j)&>R(x^{j+1})\ge R(z), \label{eq:descent}\\
  R_i(x_i^j)&\le R(x^{j+1})\qquad(i\in S_j\setminus E). \label{eq:good}
\end{align}
\end{lemma}
\begin{proof}
Write $r_0=R(z)$. Whenever $R(x^{j+1})\ge r_0$, the strict inequality
in \eqref{eq:descent} follows from the recorded pair $(v^j,x^{j+1})$
and \eqref{eq:rankineq}. We find $j$ by maximizing the rank over a
suffix of one phase.

\runin{Case 1. A phase of sign $\eta$ ends at $R(y)\ge r_0$.}
In this phase let $I=\{t\in[T]:\tau_t=\eta\}$. For $t\in I$ let
$E_t$ consist of the coordinates in $S_t$ that fail at $t$. By
Lemma~\ref{lem:scalar} and $|I|\ge T/2$,
\begin{equation}\label{eq:weightfail}
 \sum_{t\in I}\wt(E_t)=
 \sum_{i=1}^k\wt_i|\{t\in I:i\in E_t\}|
 \le (T/32)\wt([k])\le |I|\eps\wt([k]).
\end{equation}
Fix $t\in I$ with $\wt(E_t)\le\eps\wt([k])$. Choose $t\le j\le T$ with
\begin{equation}\label{eq:suffix}
             R(x^{j+1})=\max_{t<s\le T+1} R(x^s)\ge R(y)\ge r_0.
\end{equation}
If $j>t$, then $x^j$ itself belongs to this suffix, so $E=\varnothing$
works even if $\tau_j\ne\eta$. If $j=t$, take $E=E_t$. Each
$i\in S_t\setminus E_t$ has a later witness $s_i>t$ with
$x_i^t\le x_i^{s_i}$ for $\eta=+$, or $x_i^t\ge x_i^{s_i}$ for
$\eta=-$. In either direction,
\[
             R_i(x_i^t)\le R_i(x_i^{s_i})\le R(x^{s_i})\le R(x^{j+1}).
\]
The times $s_i$ may all be different. One maximum bounds all the
coordinate ranks (Figure~\ref{fig:suffix}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt,font=\small]
  \foreach \y in {0,-1.62}{
    \begin{scope}[shift={(0,\y)}]
      \fill[accent!9] (4.43,-.39) rectangle (11.12,.42);
      \draw[accent,densely dashed] (4.43,-.39) rectangle (11.12,.42);
      \node at (2.2,0) {$x^t$};
      \node at (10.24,0) {$x^{T+1}$};
    \end{scope}
  }
  \node[anchor=west] at (-.1,0) {$(a)\ j=t$};
  \node[anchor=west] at (-.1,-1.62) {$(b)\ j>t$};
  \node[accent] at (7.78,.72) {suffix in \eqref{eq:suffix}};
  \node[draw=accent,line width=.86pt,fill=white,inner sep=3pt] at (5.15,0) {$x^{t+1}$};
  \draw[-{Stealth},line width=.84pt] (2.57,0)--(4.57,0) node[midway,above] {$v^t$};
  \node at (7.78,0) {$\cdots$};
  \node[anchor=west] at (11.34,0) {$E=E_t$};
  \draw[-{Stealth},hint] (2.57,-1.62)--(4.57,-1.62);
  \node at (5.15,-1.62) {$x^{t+1}$};
  \node at (5.95,-1.62) {$\cdots$};
  \node at (6.67,-1.62) {$x^j$};
  \draw[-{Stealth},line width=.84pt] (7.03,-1.62)--(8.04,-1.62) node[midway,above,inner sep=1pt] {$v^j$};
  \node[draw=accent,line width=.86pt,fill=white,inner sep=3pt] at (8.67,-1.62) {$x^{j+1}$};
  \node at (9.48,-1.62) {$\cdots$};
  \node[anchor=west] at (11.34,-1.62) {$E=\varnothing$};
\end{tikzpicture}
\caption{The framed term maximizes the rank in the dashed interval.
The arrow labelled $v^j$ ends at the answer $f(v^j)$. In (a) the
edge starts outside the interval, so we use the successful predictions
at $t$. In (b) both ends are in the interval.}
\label{fig:suffix}
\end{figure}
\FloatBarrier

\runin{Case 2. Every phase of sign $\eta$ ends at $R(y)<r_0$.}
Let $\lambda=l$ when $\eta=+$ and $\lambda=r$ when $\eta=-$.
Initially $R(\lambda)=0$. A phase of sign $\eta$ replaces its rank by
$\max\{R(\lambda),R(y)\}$, and the other phases leave $\lambda$
unchanged. Thus $R(\lambda)<r_0$ throughout. The node must have
returned the other accumulator. There are more than $16L$ phases of
the opposite sign, and every such phase satisfies $R(y)\ge r_0$.
Indeed, when $\eta=+$, the returned meet $z$ is at most each negative
endpoint. When $\eta=-$, the returned join $z$ is at least each
positive endpoint and $R$ is nonincreasing.

In each opposite phase use the values of $l,r$ at its start and set
\begin{equation}\label{eq:midex}
 E_0=
 \begin{cases}
  \{i:q_i>\max\{l_i,y_i\}\},&\eta=+\quad (\text{negative phase}),\\
  \{i:q_i<\min\{r_i,y_i\}\},&\eta=-\quad (\text{positive phase}).
 \end{cases}
\end{equation}
The gaps $g_i=[r_i-l_i]_+$ never increase. Membership in $E_0$ implies
$g_i>0$, even though other coordinates may have crossed. In the first
case $r_i'\le y_i\le q_i-1$, giving $g_i'\le[\floor{g_i/2}-1]_+$.
In the second case $l_i'\ge y_i\ge q_i+1$, giving
$g_i'\le[\ceil{g_i/2}-1]_+$. Thus each occurrence at least halves
a positive integer initially at most $n-1$. Each coordinate occurs
at most $L$ times. Summing with the fixed weights $\wt$, the total
over these phases is at most $L\wt([k])$. We can choose one with
$\wt(E_0)\le\eps\wt([k])$.

Choose $0\le j\le T$ maximizing $R(x^{j+1})$ in this phase. The
maximum is at least $R(y)$. If $j>0$, then $R(x^j)\le R(x^{j+1})$ by maximality, and
$E=\varnothing$ works.
If $j=0$, we have $S_0=[k]$ and take $E=E_0$. For $i\notin E_0$,
\eqref{eq:midex} and the direction of $R_i$ give
\[
 R_i(q_i)\le\max\{R(\lambda),R(y)\}\le R(x^{j+1}).
\]
Only an edge labelled $0$ or $\eta$ ever required a nonempty $E$.
\end{proof}

\runin{Why the time may depend on the weights.}
Consider the averaging step \eqref{eq:weightfail} alone. On $[3]^{32}$
take $32$ predictions with $x_i^t=2$ if $i=t$ and $1$ otherwise,
ending with $x^{33}=\mathbf1$. Predict $+$ at every coordinate and
time, as in the small-alphabet rule of Section~\ref{sec:shortcuts}.
Each coordinate fails once, but $E_t=\{t\}$ is never empty.
For any given weights, a lightest coordinate gives a time of weight
at most $\wt([32])/32$. Conversely, for any prescribed $t$ put
$\wt_t=4$ and all other weights equal to one. Then
$\wt(E_t)=4>35/16$. Thus the averaging hypothesis gives
$\forall\wt\,\exists t$ and cannot give $\exists t\,\forall\wt$.
This is an example about prediction sequences. We make no claim that
a particular monotone oracle generates it.

\subsection{Counting exceptions on the path}

Start with $\wt_i=1$ for all $i$. Once the proof chooses an edge and
its $E$, double $\wt_i$ for $i\in E$ and leave all other weights
unchanged. Recall that the algorithm itself halves $Z_i$ on all of $S$.

\runin{Why use two weights?}
The vote should give more influence to a coordinate that has seldom
been selected. The proof should make it expensive to keep treating a
selected coordinate as exceptional. Using $Z$ for both tasks would
fail even as a counting argument. Take $k=16$ and a path of edges labelled
$0$. Each edge selects all coordinates. Set $E=\{1\}$ each time. All the $Z_i$ remain equal. Thus
$Z(E)=Z([k])/16$ on every edge, although every entry in the first list
is exceptional. The path to the first leaf already has this selection
pattern. Example~\ref{ex:count} shows what would go wrong there.

With a separate weight $\wt$, the first exception raises the share of
coordinate one from $1/16$ to $2/17$. It can no longer be exceptional
on the very next edge. Lemma~\ref{lem:lift} applies to these new weights
because it allows us to choose the child \emph{after} specifying $\wt$.
Along the resulting path, $Z_i$ records how many entries the list
contains and $\wt_i$ records how many may be bad. To bound the rank of
the median it will suffice to prove $Z_i\wt_i^2<1$.

\begin{lemma}\label{lem:median}
On any path of length $J$ satisfying \eqref{eq:select} and
\eqref{eq:admissible} with these updates, let $e_i$ be the number of
edges with $i\in E$. Then $2e_i<m_i$ for every $i$.
\end{lemma}
\begin{proof}
On one edge, $\sum_i Z_i$ decreases by $Z(S)/2$, and $\sum_i\wt_i$
increases by $\wt(E)$. Both sums start at $k$. After $J$ edges,
$Z_i=2^{-m_i}\le k(3/4)^J$ and $\wt_i=2^{e_i}\le k(17/16)^J$, so
\begin{equation}\label{eq:depth}
 2^{2e_i-m_i}=Z_i\wt_i^2
       \le k^3\left(\frac34\left(\frac{17}{16}\right)^2\right)^J
       = k^3(867/1024)^J\le 1/2 .
\end{equation}
The last step uses \eqref{eq:bounds}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:box}]
Our goal is to trace a violation from the root to a leaf and use
the median to contradict $R(x)=\max_i R_i(x_i)$. Run $\Node$ on the empty
path, starting with $\HH=\varnothing$.
If its return violates \eqref{eq:cross}, Lemma~\ref{lem:rankcheck}
gives a compatible $R$ positive on that return. Apply
Lemma~\ref{lem:lift} at the root and then at each chosen child,
updating $\wt$ along the path. Every pair used belongs to the final
$\HH$. Thus we can keep $R$ fixed even though the next node was
executed earlier. The ranks of the returns strictly increase.

Let $z_*$ be the return at the resulting leaf. At each nonexceptional
selection of $i$ on this path, \eqref{eq:descent} and \eqref{eq:good}
give $R_i(x_i^j)<R(z_*)$. By Lemma~\ref{lem:median}, strictly more
than half of the entries of list $i$ have this property. For
nondecreasing $R_i$ these entries form a prefix of the sorted list.
For nonincreasing $R_i$ they form a suffix. Either contains position
$\ceil{m_i/2}$, even when $m_i$ is even. Hence
$R_i((z_*)_i)<R(z_*)$ for every $i$, contradicting the definition
of $R$.

Each internal node has $N(T+1)=C$ children. There is exactly one
query per edge outside the child call, and no query at a leaf. Counting
repetitions, the number of queries is
$\sum_{j=1}^J C^j\le 2C^J$. A single child serves all coordinates.
In particular, there is no factor of $k$ in the branching count.

We can compute $J$ by increasing it until $2k^3\,867^J\le1024^J$
and compare the votes using the integers $2^J Z_i$. At a node,
maintaining the path, sorting the leaf lists and running the scalar
rules cost a polynomial in $k,L,J,N,T$ with fixed degrees. We may
append each query-answer pair to a sequential list. The algorithm never computes the ranks, the path chosen in
the proof or the exception weights.
Multiplying the local cost by the number of nodes gives the asserted
polynomial in $C^J,k,L$.
\end{proof}

\section{An explicit exponent}\label{sec:refine}

On every edge with label $+$ or $-$, only that sign can use a nonempty exception set.
A leaf can read the sign labels on its path. It can therefore bound
separately how many selected values may be too small and how many
may be too large. This changes the order statistic used at the leaf.

\begin{corollary}\label{cor:29}
For all $n,k\ge1$, the number of queries in Theorem~\ref{thm:main}
can be bounded by
\[
               k+1+2^{436} k^{1138} L^{29\log k+12}.
\]
\end{corollary}
\begin{proof}
We first reduce the exception budget, then use the sign labels
to find a position guaranteed to lie in both rank sublevel sets.
Use $\eps=1/510$, $N=1020L+1$, $\delta=2^{-14}$ and $T=(2^{42}L)^{10}$.
Lemma~\ref{lem:levels} with ten levels gives failure
fraction at most $\alpha=((1+\delta)^2(1/2+\delta))^{10}$.
Here $2\alpha<1/510$, so \eqref{eq:weightfail} still holds with
$\alpha T$ in place of $T/32$. In Case 2 of Lemma~\ref{lem:lift},
more than $510L$ opposite phases suffice. This proves the same
one-edge conclusion with the new $\eps$.

Use $Z_i=5^{-m_i}$ when selecting coordinates. In the proof multiply
$\wt_i$ by $125=5^3$ for each exception. After $j$ edges write
$j_\eta$ for the number with label $0$ or $\eta$. An edge counted in
$j_\eta$ multiplies the total weight for sign $\eta$ by at most
$A=1+124/510=317/255$. All other edges preserve it. Thus a path
traced with sign $\eta$ has at most
\[
                  E_\eta=\floor{\log_{125}(kA^{j_\eta})}
\]
exceptions in each coordinate. Both bounds $E_+,E_-$ are computable
from the labels, regardless of which rank was used to trace the path.

On an edge labelled $+$ or $-$, the sum of the $Z_i$ falls by a
factor of at least $5/3$ and just one of $j_+,j_-$ increases.
An edge labelled $0$ selects all coordinates, so the sum falls by a
factor of five and both counts increase. Multiply the cube of the
bound on $Z_i$ by the two bounds on exception weights to obtain
\begin{equation}\label{eq:refined}
 125^{E_++E_--m_i}\le Z_i^3 k^2 A^{j_++j_-}\le k^5\rho^j,\qquad
 \rho=\max\{(3/5)^3 A,A^2/125\}=\frac{2853}{10625}.
\end{equation}
Since $2^{55}\,2853^{29}<10625^{29}$, at depth
$J'=\max\{1,\ceil{(29/11)\log k}\}$ we have $k^5\rho^{J'}<1$.
For $k=1$ this uses just $\rho<1$. Thus $E_++E_-<m_i$.

Return entry $E_-+1$ in each sorted list. For sign $+$, the
entries with $R_i(x_i)<R(z_*)$ form a prefix of length at least $m_i-E_+\ge E_-+1$. For sign $-$, the corresponding
suffix starts no later than $E_-+1$. In both cases the same rank
contradiction follows. The floors in $E_\eta$ can be computed by
comparing integer powers after clearing $255^{j_\eta}$, and $J'$ by
comparing $2^{11J'}$ with $k^{29}$, starting at $J'=1$.

Finally, $1021(2^{420}+1)\le 2^{431}$ gives $C'=N(T+1)\le
2^{431}L^{11}$. Since $\ceil{\log(k+1)}\le k$ and $4/\log(4/3)<10$,
we have $H\le10kL$. Also
$J'\le (29/11)\log k+1$. With the modified parameters,
\eqref{eq:total} gives
\[
  2H(C')^{J'}\le 20\cdot 2^{431}k^{1+431\cdot29/11} L^{29\log k+12}
             \le 2^{436} k^{1138} L^{29\log k+12}.
\]
\end{proof}

The width rule gives a slightly smaller prefactor with the same
order statistic. Indeed, $k(n-1)+1\le kn$ implies
$B_*\le \ceil{\log k}+\ceil{\log n}\le kL$. Substituting in
\eqref{eq:width-cost} gives
\[
 Q'_{\mathrm{width}}(k,n)
 \le 2B_*(C')^{J'}\le 2^{432}k^{1138}L^{29\log k+12}.
\]

\section{Future work}\label{sec:future}

Can the exponent of $1+\log n$ be brought down to
$\ceil{\log k}+O(1)$ while keeping a polynomial factor in $k$?
This would approach the exponent of \cite[Theorem~2]{CGLRY} uniformly
in the dimension. In our argument the coefficient of $\log k$ comes
from multiplying the degree of the number of children in $L$ by the depth
needed to separate the two ends of a sorted list. One concrete
approach is to seek a shorter vector prediction rule such that, for
each resulting sequence and the set $I$ of times matching the phase
sign,
\[
 \forall\,\wt>0\quad\exists\,t\in I\qquad
              \wt(E_t)\le\eps\wt([k]).
\]
This is all that Case 1 needs. It allows the choice of time
to depend on the weights and dispenses with the uniform average in
\eqref{eq:weightfail}.
The predictions must be made without knowing the weights, which depend
on the path chosen after the transcript is known.

\appendix
\section{Scalar sign rules}\label{sec:sign}

\subsection{A construction with explicit constants}

We use the hierarchy of blocks and multiplicative updates of
Chen, Gao, Li and Yannakakis \cite[Section~3]{CGLY}. We round up the
mass of a failure set at each level and compare the products of the
rounded masses. The following calculation gives the two parameter
choices used in the paper.

\begin{lemma}\label{lem:levels}
Fix integers $r\ge2$ and $h\ge1$. Let $\delta=1/r$, $B_0=r^3L$
and $T=B_0^h$. A deterministic sign rule runs in time polynomial
in $T,L$ and has failure fraction at most
\begin{equation}\label{eq:alpha}
                  \big((1+\delta)^2(1/2+\delta)\big)^h
\end{equation}
on every sequence of $T+1$ values in $[n]$.
\end{lemma}
\begin{proof}
We will bound the number of failures by assigning a score to each
time. At each level we control the sum of the scores. At a failed
time every level contributes a factor, and their product is large. Partition the prediction times $1,\ldots,T$ at each level $j=0,\ldots,h$
into consecutive blocks of length $B_0^j$. Each block at level $j\ge1$
has $B_0$ children at level $j-1$ and its own weights $W_j(s)$ for
$s\in[n]$, all initially one. We suppress the block index. The weights
are constant within a child and are updated at its end.

\runin{Prediction.}
A failure at $t$ requires every later value to be in the corresponding
set $A_t^\sigma$ below. In the blocks containing $t$, compute
\[
 A_t^+=\{s\in[n]:s<z_t\},\quad A_t^-=\{s\in[n]:s>z_t\},\qquad
 q_j^\sigma(t)=\frac1r\max\left\{1,\ceil*{\frac{rW_j(A_t^\sigma)}{W_j([n])}}\right\}.
\]
Choose the sign $\sigma_t$ minimizing $\prod_{j=1}^h q_j^\sigma(t)$,
breaking ties in favor of $+$. The two sets are disjoint and rounding
increases each ratio by at most $\delta$. Thus $q_j^++q_j^-\le1+2\delta$,
and the geometric mean bound gives
\begin{equation}\label{eq:prod}
 \prod_{j=1}^h q_j^{\sigma_t}(t)
 \le\left(\prod_{j=1}^h q_j^+(t)q_j^-(t)\right)^{1/2}\le (1/2+\delta)^h .
\end{equation}

\runin{Updates.}
Keep the quantities at prediction time and put
\[
 P_j(t,s)=\frac{\one\{s\in A_t^{\sigma_t}\}}{q_j^{\sigma_t}(t)},\qquad
 s_0(t)=1 .
\]
On learning $z_b$ at the right boundary of a level-$j$ block $[a,b)$,
$j\ge1$, set $s_j(t)=s_{j-1}(t)P_j(t,z_b)$ for $t$ in that block.
At the end of each child $C$ of a level-$j$ block update the parent by
\begin{equation}\label{eq:mw}
 G_C(s)=\frac{\sum_{t\in C}s_{j-1}(t)P_j(t,s)}
               {\sum_{t\in C}s_{j-1}(t)},\qquad
 W_j(s)\gets W_j(s)(1+\delta^2G_C(s)).
\end{equation}
Take $G_C=0$ when the denominator vanishes. When several blocks end
together, process lower levels first. This makes the $s_{j-1}$ values
available before the update in \eqref{eq:mw}. At each $b\le T$ this
work precedes the prediction at $b$. The last value $z_{T+1}$ is used
only to finish the analysis.

\runin{A bound in one block.}
With the weights just before the update, the weighted mean of
$P_j(t,\cdot)$ is at most one by the rounding rule. These weights were
the same for all $t\in C$, so the mean of $G_C$ is also at most one.
Hence the final total weight in the parent is at most
$n(1+\delta^2)^{B_0}$. For one fixed $s$, use $0\le G_C(s)\le1/\delta$
and $\ln(1+x)\ge x/(1+x)$ for $x\ge0$ to get
\[
 \frac{\delta^2}{1+\delta}\sum_C G_C(s)
 \le\sum_C\ln(1+\delta^2G_C(s))
 =\ln W_j^{\mathrm{final}}(s)\le\ln n+B_0\delta^2.
\]
Dividing and using $\ln n\le L=B_0\delta^3$ yields
\begin{equation}\label{eq:mwavg}
 \frac1{B_0}\sum_C G_C(s)
 \le (1+\delta)\left(1+\frac{\ln n}{B_0\delta^2}\right)
 \le (1+\delta)^2 \qquad (s\in[n]).
\end{equation}

\runin{From blocks to failures.}
For every level-$j$ block $I$ we claim
$\sum_{t\in I}s_j(t)\le B_0^j(1+\delta)^{2j}$. At level zero each block consists of one time $t$ with $s_0(t)=1$. If $I=[a,b)$, then by the induction hypothesis and
\eqref{eq:mwavg}, summing over its children gives
\[
 \sum_{t\in I}s_j(t)
 =\sum_C G_C(z_b)\sum_{t\in C}s_{j-1}(t)
 \le B_0^{j-1}(1+\delta)^{2j-2}\sum_C G_C(z_b)
 \le B_0^j(1+\delta)^{2j}.
\]
A zero denominator contributes zero on both sides of the equality.
If $t$ fails, the right boundary of every block containing $t$ is
later than $t$ and its value belongs to $A_t^{\sigma_t}$. Hence
$s_h(t)\ge(1/2+\delta)^{-h}$ by \eqref{eq:prod}. Comparing with
the bound $T(1+\delta)^{2h}$ for the top block proves \eqref{eq:alpha}.

\runin{Exact computation.}
Let $D_0=\operatorname{lcm}(1,\ldots,r)$. Each $P_j(t,s)$ is zero
or $r/d$ with $1\le d\le r$. We can represent $s_j(t)$ with denominator
$D_0^j$ and numerator bounded by $(rD_0)^j$. Thus the fractions
$G_C(s)$ for one child have a common denominator independent of $s$,
and numerators and denominator of $O_{r,h}(\log(T+1))$ bits.
At each update clear the common denominator of all factors
$1+\delta^2G_C(s)$. This rescales all weights equally. The integers
then have $O_{r,h}(B_0\log(T+1))$ bits. All functions of $s$ used in
the updates are constant between cuts at the observed $z_t$ and
$z_t+1$. Store the $O(T)$ intervals, splitting when necessary, and
multiply by interval lengths when summing. Lengths cost at most $L$
bits. This gives the claimed time without enumerating $[n]$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:scalar}]
Apply Lemma~\ref{lem:levels} with $(r,h)=(20,7)$. Then
\eqref{eq:alpha} is $(4851/8000)^7<1/32$ and $B_0=8000L$.
\end{proof}

\subsection{Optimal length at fixed accuracy}\label{sec:sharp}

How many predictions are needed to guarantee a given failure fraction?
For $0<\alpha<1$ let $T_\alpha(n)$ be the least positive $T$ for which
some deterministic sign rule fails at most $\alpha T$ times on every
word in $[n]^{T+1}$. The lower bound needs special care when
$1/\alpha$ is a power of two.

\begin{proposition}\label{prop:sharp}
For every fixed $0<\alpha<1$, as $n\to\infty$,
\[
 T_\alpha(n)=\Theta_\alpha(L^d),\qquad
 d=1+\floor{\log(1/\alpha)}.
\]
\end{proposition}
\begin{proof}
Since $2^{-d}<\alpha\le 2^{1-d}$, we may choose a fixed integer $r$
so large that \eqref{eq:alpha} with $h=d$ is less than $\alpha$.
Lemma~\ref{lem:levels} then gives the upper bound.

For the lower bound we use the interval adversary of
Jung \cite[Theorem~1(1)]{Jung}. Its stated guarantee of at least
$T/2^{d-1}$ failures does not by itself exclude equality. We keep
the full contribution of the last group in that proof. We also
use consecutive subintervals without intervening points.

Fix an integer $b\ge1$. On any interval of
\[
             M_d=(2^{b+1}-1)(2^b-1)^{d-1}
\]
consecutive integers, for each $1\le T\le b^d$ the adversary can
present $T$ values followed by an unpredicted final value, all in
the interval. It can force all $T$ predictions to fail if $d=1$ and
\emph{strictly more} than $T/2^{d-1}$ failures if $d\ge2$.
The rule may depend on an arbitrary prior history. We induct on $d$.
When $d=1$, present the midpoint and keep the strict lower half
after $+$ or the strict upper half after $-$. After $T$ steps
$2^{b+1-T}-1$ values remain. Use any of them as the final value.

Let $d\ge2$. Partition the interval into $2^b-1$ blocks of size
$M_{d-1}$. Split the $T$ times into at most $b$ nonempty consecutive
groups of lengths $u_j\le b^{d-1}$. In the middle remaining block,
apply the induction hypothesis with $d-1$ to this group. Compute the
adversary's proposed final value without revealing it yet. At least
$u_j/2^{d-2}$ predictions in the group would fail with that value.

For each nonfinal group choose a sign accounting for at least half
of these failures. For $+$ retain only blocks strictly below the current block,
and for $-$ only those strictly above. Omit the proposed final value.
All subsequent values lie on the retained side, so all the counted
failures of the chosen sign persist. Each such group contributes at
least $u_j/2^{d-1}$ failures. Before group $j\le b$ the number of
remaining blocks is $2^{b-j+1}-1$, so the middle block exists.
For the last group reveal the proposed final value. Its contribution
is at least $u_j/2^{d-2}>u_j/2^{d-1}$. This proves the strict claim.

For large $n$ take $b=\floor{(\log n-1)/d}$. Then
$M_d<2^{bd+1}\le n$. Every $1\le T\le b^d$ is ruled out since
$\alpha<1$ for $d=1$ and $\alpha\le 2^{1-d}$ otherwise. Thus
$T_\alpha(n)>b^d$, as required.
\end{proof}

For example, take $d=b=2$ and $T=4$. The three blocks in $[21]$
have size seven. With signs $+,-,+,-$ and ties resolved in favor of
$+$, the first group is $11,9$ with proposed final value $10$.
Moving to the lower block gives the full word $11,9,4,2,3$.
The first group retains one failure, and the last retains both.

At the accuracy of Lemma~\ref{lem:scalar}, we have $T_{1/32}(n)=\Theta(L^6)$, and $(r,h)=(36,6)$ suffices
in Lemma~\ref{lem:levels}. Algorithm~1 uses $(20,7)$ for its simpler
constants. For the target $1/1020$ in Corollary~\ref{cor:29} the
optimal degree is ten. These lower bounds concern a single sign rule
on arbitrary inputs. They give no lower bound on the number of
queries needed for a fixed point.

\runin{Between consecutive powers of $L$.}
For a fixed integer $s\ge1$, let $L^s=o(T)$ and $T=o(L^{s+1})$
as $n\to\infty$. The optimal worst-case failure fraction then tends to
$2^{-s}$. Indeed, eventually $T<T_{2^{-s}}(n)$ by
Proposition~\ref{prop:sharp}. Conversely, fix $2^{-s}<\beta<2^{1-s}$.
Restart a rule of length $T_\beta(n)=O_\beta(L^s)$ on consecutive
groups of that many prediction times, using the value just after each
group as its final value. Any failure in the full word is a failure
in its group. Even counting the entire incomplete group as failures,
the fraction is at most $\beta+T_\beta(n)/T$. Let $\beta$ decrease to
$2^{-s}$ after taking the upper limit.

\section{Conditional bounds at every node}\label{sec:anchors}

The path proof considers just one violation. Here we prove a stronger
statement about all nodes by induction from the leaves. The statement
also gives tests for stopping early. Throughout this appendix we use
the parameters of Algorithm~1.

\subsection{Adding a condition to an extremal fixed point}

For $u,v\in B$, let $\nu$ and $\mu$ denote greatest and least fixed
points in $B$, respectively, and define
\begin{equation}\label{eq:K}
 \Kp(u)=\nu x.\,(u\vee\Lh(x)),\qquad
 \Km(v)=\mu x.\,(v\wedge\Uh(x)).
\end{equation}
Thus $\Kp(a)=P$ and $\Km(b)=D$. With no queries $\Kp(u)=u$ and
$\Km(v)=v$. The conditions can be different at the same node.

\begin{lemma}\label{lem:closure}
Both maps are monotone in their argument, with
$u\le\Kp(u)$ and $\Km(v)\le v$. Extending the transcript can only
increase $\Kp$ and decrease $\Km$, pointwise. Both maps are idempotent.
\end{lemma}
\begin{proof}
Compare the iterates from $b$ or $a$ term by term using
\eqref{eq:envelopes}. The inequalities with $u,v$ follow from the
fixed point equations. For idempotence, let $U=\Kp(u)$. Every step
$x'=u\vee\Lh(x)$ in the iteration from $b$ has $x'\ge U\ge u$, so
$x'=U\vee\Lh(x)$ as well. Replacing $u$ by $U$ preserves the entire
iteration. For $V=\Km(v)$ every step $x'=v\wedge\Uh(x)$ from $a$
has $x'\le V\le v$, hence $x'=V\wedge\Uh(x)$. This proves both claims.
\end{proof}

The corresponding form of Lemma~\ref{lem:rankcheck} is
\begin{equation}\label{eq:conditionalrank}
 \begin{aligned}
 z\le\Kp(u)&\iff \forall\,p\quad (p(u)=0\ \Rightarrow\ p(z)=0),\\
 z\ge\Km(v)&\iff \forall\,d\quad (d(v)=0\ \Rightarrow\ d(z)=0).
 \end{aligned}
\end{equation}
The quantifiers range over compatible ranks. For example, if $p(u)=0$
then $p(u\vee\Lh(x))\le[p(x)-1]_+$. Conversely, the descending
iteration with $u$ in \eqref{eq:K} defines the same threshold ranks
as in Lemma~\ref{lem:rankcheck}, now vanishing on $[a,\Kp(u)]$.
The proof of compatibility uses $w\le u\vee\Lh(b^j)$ when $v'\le b^j$
and $(v',w)\in\HH$. For the second line use $d(v)=0$ and
$w\ge v\wedge\Uh(a^j)$ when $v'\ge a^j$. The zero set of the rank
from this iteration is $[\Km(v),b]$.

\subsection{The simultaneous guarantee}

For $I\subseteq[k]$, let $x^{+,I}$ agree with $x$ on $I$ and with $a$
elsewhere. Define $x^{-,I}$ using $b$ instead of $a$. A positive record
is a pair $(u,\wt)$ and a negative record a pair $(v,\wt)$. At the root
start with $(a,\one)$ and $(b,\one)$ on the respective sides.
Across an edge $(x,S,\tau)$, form a child record for \emph{every}
exception set $E\subseteq S$ allowed by \eqref{eq:admissible} for
that record's sign and weights. The two rules are
\begin{equation}\label{eq:record}
 \begin{aligned}
 (u,\wt)&\longmapsto (u\vee x^{+,S\setminus E},\wt^E),\\
 (v,\wt)&\longmapsto (v\wedge x^{-,S\setminus E},\wt^E),
 \end{aligned}
 \qquad \wt_i^E=2^{\one\{i\in E\}}\wt_i .
\end{equation}
The parent's records stay unchanged throughout all its phases. These
families describe what a single return must satisfy. The algorithm
never enumerates them.

\begin{proposition}\label{prop:invariant}
At the instant a node returns $z$, its current transcript satisfies
\begin{equation}\label{eq:node}
 \begin{aligned}
 z&\le\Kp(u) &&\text{for every positive record }(u,\wt),\\
 z&\ge\Km(v) &&\text{for every negative record }(v,\wt).
 \end{aligned}
\end{equation}
In particular, the parent need not have queried $z$ yet.
\end{proposition}

\begin{proof}
We use induction on the remaining depth. At a leaf, fix a positive
record. By Lemma~\ref{lem:median}, strictly more than half of the
selected values in each list were included in the joins defining $u$.
Thus the lower median is at most $u_i$. For a negative record, strictly
more than half are at least $v_i$, so the lower median is at least
$v_i$. Lemma~\ref{lem:closure} gives \eqref{eq:node}.

\runin{A transition.}
At an internal node we can use the final transcript of that node
throughout, since bounds established for an earlier transcript persist.
Each child satisfies \eqref{eq:node} by induction. Use its recorded
answer $(v^j,x^{j+1})$ and \eqref{eq:envelopes} to obtain
\begin{equation}\label{eq:trans}
 \begin{aligned}
  x^{j+1}&\le\Lh\big(\Kp(u\vee(x^j)^{+,S_j\setminus E})\big),\\
  x^{j+1}&\ge\Uh\big(\Km(v\wedge(x^j)^{-,S_j\setminus E})\big).
 \end{aligned}
\end{equation}
Each line holds for every parent record of its sign and each of its
allowed sets $E$. Indeed, the argument of $\Lh$ lies above $v^j$ in
the first line, and the argument of $\Uh$ lies below $v^j$ in the
second. The two lines may use different sets.

\runin{A phase of the record's sign.}
Fix a positive record and a positive phase. By \eqref{eq:weightfail}
there is a time $t$ of sign $+$ for which the selected failures $E_t$
are allowed. Write $H_t=\bigvee_{j=t+1}^{T+1}x^j$ and
$U=\Kp(u\vee H_t)$. Successful predictions give
$(x^t)^{+,S_t\setminus E_t}\le H_t$. For $j>t$ we have $x^j\le H_t$
and use the empty exception set. Thus \eqref{eq:trans} bounds every
term of $H_t$ by $\Lh(U)$. It follows that
\[
               U=u\vee H_t\vee\Lh(U)=u\vee\Lh(U).
\]
The greatest fixed point gives $y\le H_t\le U\le\Kp(u)$.
For a negative record and phase, choose $t$ of sign $-$ and put
$M_t=\bigwedge_{j=t+1}^{T+1}x^j$, $V=\Km(v\wedge M_t)$.
Now $(x^t)^{-,S_t\setminus E_t}\ge M_t$, so $M_t\ge\Uh(V)$ and
$V=v\wedge\Uh(V)$. The least fixed point gives $y\ge M_t\ge V\ge\Km(v)$.
The time can vary with the record. Every phase endpoint satisfies
all bounds of its sign, and consequently throughout the node
\begin{equation}\label{eq:lr}
                 l\le\Kp(u),\qquad r\ge\Km(v)
\end{equation}
for all records on their respective sides.

\runin{A phase of the opposite sign.}
We show that a phase whose $E_0$ in \eqref{eq:midex} has weight at
most $\eps\wt([k])$ meets the opposite record's bound as well.
In a positive phase fix a negative record, set
$M=\bigwedge_{j=1}^{T+1}x^j$ and $V=\Km(v\wedge M)$. Then $V\le v$,
$V\le M\le y$, and $V\le\Km(v)\le r$ by \eqref{eq:lr}. Outside $E_0$,
$q_i\ge\min\{r_i,y_i\}\ge V_i$. Thus
$v\wedge q^{-,[k]\setminus E_0}\ge V$. For $j\ge1$,
$v\wedge(x^j)^{-,S_j}\ge V$ as well. By Lemma~\ref{lem:closure},
applying $\Km$ to these expressions preserves the lower bound
$\Km(V)=V$. In \eqref{eq:trans} take $E_0$ initially and the empty
set afterwards. We obtain $M\ge\Uh(V)$, so $V=v\wedge\Uh(V)$ and
$\Km(v)\le V\le y$.

In a negative phase fix a positive record, set
$H_0=\bigvee_{j=1}^{T+1}x^j$ and $U=\Kp(u\vee H_0)$. Now
$U\ge u$, $U\ge H_0\ge y$, and $U\ge\Kp(u)\ge l$. Outside $E_0$,
$q_i\le\max\{l_i,y_i\}\le U_i$. Hence both
$u\vee q^{+,[k]\setminus E_0}$ and the later $u\vee(x^j)^{+,S_j}$
are at most $U$. Applying $\Kp$ preserves this upper bound since
$\Kp(U)=U$. We get $H_0\le\Lh(U)$, whence $U=u\vee\Lh(U)$ and
$y\le U\le\Kp(u)$.

\runin{Returning from the node.}
If the node returns $l$, it already meets all positive bounds.
If some negative record fails, fix it for the rest of the argument.
Every positive endpoint satisfies $y\le l$ for the final $l$, so each
fails this negative bound. Thus each of the more than $16L$ positive
phases has $\wt(E_0)>\wt([k])/16$. By the gap calculation after
\eqref{eq:midex} their total weight is at most $L\wt([k])$, a
contradiction. If the node returns $r$, it meets all negative bounds.
A failed positive record would fail at every negative endpoint
$y\ge r$, giving the same contradiction. This completes the induction.
\end{proof}

\subsection{Three changes that break the argument}\label{sec:counter}

These examples concern the full recursion, without early stopping.
Write $\mathbf c$ for the constant vector with entry $c$.
The last two examples disprove the simultaneous guarantee
\eqref{eq:node} for the indicated changes. They do not rule out a
different proof of a root guarantee.

\Needspace{8\baselineskip}
\begin{example}[Keeping $Z$ constant]\label{ex:uniform}
Keep $Z_i=1$ and take $f(x)=(1,1,3)$ on $[3]^3$. In the first phase
of every internal node, $x^1=(1,1,3)$ and the initial predictions
of Appendix~\ref{sec:sign} are $+,+,-$. Thus $S_1=\{1,2\}$.
Following this first $t=1$ edge at every level leaves the third
list empty. At the first divergence from this path, an earlier leaf must
follow the initial edge of that phase. Hence all its lists are nonempty. The empty list is
actually reached.
\end{example}

\begin{example}[Budgeting by cardinality]\label{ex:count}
Replace the weight constraint by $|E|\le k/16$. On $[5]^{16}$ every
edge to the first leaf has $S=[16]$, $x=\mathbf3$, $\tau=0$.
On each side take $E=\{1\}$ at every edge. We obtain
$u=(1,3,\ldots,3)$ and $v=(5,3,\ldots,3)$. No query has yet occurred.
Thus \eqref{eq:node} requires $5\le z_1\le1$, regardless of the
choice at the leaf. The same contradiction follows if the budget
is $Z(E)\le Z([k])/16$, since all $Z_i$ remain equal on this path.
\end{example}

\begin{example}[Taking the last selected value]\label{ex:last}
On $[5]^{16}$ take the identity map and replace each median by the
last selected value. At the first node of depth $J-1$, all earlier
labels on its path selected every coordinate at $\mathbf3$. Its first
phase stays at $\mathbf3$, since all coordinates receive identical
inputs and vote identically. In its second phase $q=\mathbf4$ if the
first phase was positive and $q=\mathbf2$ otherwise.

Take no earlier exceptions and $E=\{1\}$ on the new initial edge,
which meets the weight budget with equality. Just before this leaf
returns, the transcript contains only $(\mathbf3,\mathbf3)$. In the
first case $u=(3,4,\ldots,4)$ and $\Kp(u)=u$, so returning $\mathbf4$
violates the positive bound. In the second case $v=(3,2,\ldots,2)$
and $\Km(v)=v$, so returning $\mathbf2$ violates the negative bound.
The median returns $\mathbf3$ in both cases.
\end{example}

\section{Implementation and finite checks}\label{sec:tests}

The proofs do not depend on the experiments.
The source archive includes the programs and reference outputs in
\texttt{anc/}. The file \texttt{anc/README.txt} explains how to reproduce
each table and run the checks individually. To run them all, use
\mbox{\texttt{python3 -B anc}} from the root of the extracted archive with
Python 3.10 or later and a C++17 compiler. The programs generate their
own inputs. A successful run prints \texttt{Matched} for each of the six logs.

The Python implementation uses mode \texttt{paper} for the
fixed lengths of Algorithm~1. We checked the first two queries of
the example in Section~\ref{sec:algorithm} with this mode. Its full
tree is too large to run. All completed searches below use mode \texttt{short}, which keeps the median
and uses the rules below. Mode \texttt{auto} can also switch to
iteration from the bottom when its query bound is smaller. The
experiments do not run the variant of Corollary~\ref{cor:29}.

\subsection{Justifying the shortcuts}\label{sec:shortcuts}

\runin{A small alphabet.}
Predict $+$ at $z\le\floor{(n+1)/2}$ and $-$ otherwise. After a
failure all subsequent predictions have its sign. No value can fail
twice, and neither $1$ nor $n$ can fail. Excluding that endpoint,
either half has at most $\floor{(n-1)/2}$ possible failing values.
For $n=1$ there are no failures. Thus the length
$\max\{1,32\floor{(n-1)/2}\}$ suffices. We use it only when it is at
most the original $T$.

\runin{Ending a phase or a node.}
Suppose a sign has won $c>0$ times in a prefix. Count failures of
selected coordinates at those times using only the suffix up to the
current answer. If every coordinate has at most $c/16$ such failures,
the proof of \eqref{eq:weightfail} with $|I|=c$ certifies that sign
and the current endpoint. No future answer is needed.

After $c>0$ completed phases of one sign, count how often each
coordinate has occurred in the corresponding opposite record's
$E_0$ of \eqref{eq:midex}. If the counts are at most $c/16$, return
$l$ for sign $+$ or $r$ for sign $-$. Indeed, a failed opposite record
would force total weight strictly greater than $c\wt([k])/16$ over
these phases, by the proof of Proposition~\ref{prop:invariant}.
The count condition also holds at $c=16L$. If $r\le l$, either
accumulator works by \eqref{eq:lr}.

\runin{An early leaf.}
Fix a sign. After $s$ edges allowing exceptions for this sign, its
total weight in any record is at most $M_s$ given by
\[
               M_0=k,\qquad M_{s+1}=M_s+\floor{M_s/16}.
\]
This follows by integrality. Put $e(0)=0$ and, for $s\ge1$, let $e(s)$
be the bit length of $\floor{M_{s-1}/16}$, with bit length zero for
zero. The $d$-th exception of a coordinate requires
$2^{d-1}\le\floor{M_{s-1}/16}$, so $d\le e(s)$. An early median is
valid if in every nonsingleton coordinate more than $e(|\pi|)$
selected values are at most that median and more than $e(|\pi|)$
are at least it. At least one entry on each side survives in each
record. A singleton coordinate contributes its only value.

\runin{Reusing answers.}
For sign $+$, in each coordinate discard up to $e(s)$ largest values
among selections on edges allowing exceptions. Take the maximum of
the remaining values, the mandatory values, and $a_i$. The resulting
vector $u^0$ satisfies $u^0\le u$ for every positive record. Indeed,
deleting the largest values minimizes the remaining maximum. For
sign $-$ discard the smallest values instead and take the minimum
with the mandatory values and $b_i$, giving $v^0\ge v$ for every
negative record. By Lemma~\ref{lem:closure}, if
$\Km(v^0)\le\Kp(u^0)$ then any point between these two bounds
satisfies \eqref{eq:node}. For repeated inputs we can reuse the
answer in the current box. These rules only shorten the computation,
apart from polynomial work on the current path and transcript.

\subsection{Monotone maps and local checks}

The enumeration program generates scalar monotone maps
in a linear extension of the grid. At each point it tries all values
at least the maximum over its immediate predecessors, starting at one.
Taking $k$ independent scalar maps enumerates every monotone self-map
exactly once. The final check against the original table is outside
the query count. Table~\ref{tab:maps} compares the two outer rules
of Section~\ref{sec:box} on the same maps.

\begin{table}[htbp]
\centering
\caption{Exhaustive runs on monotone maps. The last two columns give the maximum query counts of the shortened procedure under the long-side and total-width rules.}
\label{tab:maps}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Grid & Scalar maps & Self-maps & Errors & Long sides & Total width\\
\midrule
$[2]^3$ & 20 & 8\,000 & 0 & 4 & 4\\
$[3]^2$ & 175 & 30\,625 & 0 & 7 & 6\\
$[5]$ & 126 & 126 & 0 & 4 & 4\\
\bottomrule
\end{tabular}
\end{table}

On $[2]^3$ the long-side rule used only final iteration. On $[3]^2$
the program checked \eqref{eq:node} at $541\,263$ node returns for
the long-side rule and $569\,910$ for the width rule, independently
filtering the supporting queries. For
the grids in Table~\ref{tab:maps}, it also enumerated all fixed points
of the conditional maps for arbitrary monotone $G$. With
$K(v)=\mu x.\,(v\wedge G(x))$, the local checks included
\[
 \left.\begin{aligned}
 Q&\ge K(v)\wedge M\\
 M&\ge G(K(v\wedge Q))\wedge G(K(v\wedge M))
 \end{aligned}\right\}\quad\Longrightarrow\quad K(v)\le M .
\]
Including the dual, all $52\,874\,750$ choices of map, sign and
$(v,M,Q)$ passed. Integer predictions agreed with a separate rational
implementation on $1\,105$ exhaustively generated words for small
block parameters and three further words. This tests the arithmetic
on small instances. Lemma~\ref{lem:levels} proves the failure bound.

For Proposition~\ref{prop:sharp}, a separate program tests the
interval adversary on $17\,976$ sign words. It checks both the
failure count and that the value at time $t$ depends only on earlier
signs for a fixed horizon. As a separate check, it computes the exact
minimax loss for $n=21$ and $T=1,2,3,4$, obtaining $1,2,3,3$.
It stores the signed predictions still lacking a witness. At each
step it maximizes over the next value and then minimizes over the sign.
At the final value there is no sign choice. For $1\le n\le6$ and
$1\le T\le4$ this calculation agrees with full game-tree enumeration.

An independent program enumerates every
relation $\HH\subseteq B\times B$, even allowing inconsistent answers.
For each sign, anchor and point it compares \eqref{eq:conditionalrank}
using all rank functions with direct enumeration of the fixed points
in \eqref{eq:K}. The numbers of relations for $[1]$, $[3]$ and $[2]^2$
were $2$, $512$ and $65\,536$. All $2\,106\,372$ comparisons passed.
The program also checks the boxes in Figures~\ref{fig:box} and~\ref{fig:rank},
the path votes illustrated by the rule in Figure~\ref{fig:votes},
the example with 32 predictions, and both rounding bounds after
\eqref{eq:midex} for all $(l_i,r_i,y_i)\in[64]^3$.

For the comparison in Figure~\ref{fig:suffix} we used all four-term
sequences in $[3]^2$, both signs and all coordinate ranks with
values in $\{0,1,2\}$. In $31\,104$ of the $472\,392$ cases both
coordinates succeeded at the first term with no common witness.
Every maximizing position passed the rank comparison, including
all ties. This check does not require the sequence to arise from
an execution.

\subsection{Repeated exceptions}\label{sec:symmetry}

Using the long-side rule, for $k\in\{16,17\}$ and $n\in\{3,5\}$ we tested the identity,
$(1,x_1,\ldots,x_1)$, $(n,x_1,\ldots,x_1)$, and the constant map
alternating $n,1$ from the first coordinate. In these 16 runs
the enumeration program checked $50\,330$ records across 178
node returns. Of these records, $49\,974$ used at least one exception.

To test repeated exceptions, a separate program also used
$k=32,64$ and added a fifth map in each dimension. With $r=\floor{k/2}$,
its first $r$ entries are $\min(n,x_k+1)$ and the others are
$\max(1,x_1-1)$. Table~\ref{tab:orbits} counts the records up to
symmetries of the data at each node. These are specified inputs,
not an enumeration of all maps in these dimensions.

\begin{table}[htbp]
\centering
\caption{Record orbits summed over nodes and signs. The maximum counts exceptions of a single coordinate in a record.}
\label{tab:orbits}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & Runs & Nodes & Record orbits & Max.\ $e_i$ & Violations\\
\midrule
16 & 10 & 110 & 834 & 1 & 0\\
17 & 10 & 110 & 832 & 1 & 0\\
32 & 10 & 138 & 5\,134 & 2 & 0\\
64 & 10 & 166 & 80\,068 & 3 & 0\\
\bottomrule
\end{tabular}
\end{table}

Take as rows of a matrix the endpoints $a,b$, the node return, every
path point and selection indicator, and all inputs and answers in the
current transcript. Group identical columns. Permutations within each
group fix all these rows, commute with \eqref{eq:record} and the two
maps in \eqref{eq:envelopes}, and preserve \eqref{eq:node}. We need
no symmetry of the oracle at unqueried points.

Within a group, keep the count of each pair of condition value and
weight. For $c$ selected coordinates with the same pair and weight $w$,
choosing $t$ exceptions costs $tw$ with multiplicity $\binom ct$.
Enumerate all choices within budget, multiplying the multiplicities
across classes and adding them for identical states. Equal counts
describe precisely one orbit, so testing one representative suffices.
For $k=16,17$ direct enumeration confirmed these multiplicities.
For $k=32$ and two consecutive edges allowing exceptions on all
coordinates, $1\,024$ of $248\,593$ choices used some coordinate twice.

\subsection{Arbitrary response tables}\label{sec:arbitrary}

Proposition~\ref{prop:invariant} holds even if answers in the same box
are supplied by an arbitrary table $B\to B$. The envelope maps remain
monotone in their arguments and vary in the required directions on
extension. Each recorded pair satisfies $w\le\Lh(v)$ and $w\ge\Uh(v)$.
These facts suffice for \eqref{eq:trans} and the induction. Deducing \eqref{eq:ends} for the true map uses its monotonicity.

An independent C++17 program runs the
shortened one-box procedure, branching over all possible answers at
each fresh query and reusing previous answers. At each terminal
transcript it enumerates all fixed points of both envelopes and
tests \eqref{eq:cross}. With $m=|B|$ and $q$ distinct queries, the
transcript accounts for $m^{m-q}$ tables. These sets are disjoint
because the procedure is deterministic. Their sizes sum to $m^m$
in each row of Table~\ref{tab:tables}. Here $k<16$, so every exception
set is empty. The tests with nonempty sets are in
Section~\ref{sec:symmetry}.

\begin{table}[htbp]
\centering
\caption{All response tables on one box. A violation means failure of \eqref{eq:cross} at the root.}
\label{tab:tables}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Grid & Tables & Terminal transcripts & Violations\\
\midrule
$[2]^2$ & 256 & 31 & 0\\
$[5]$ & 3\,125 & 93 & 0\\
$[2]^3$ & 16\,777\,216 & 21\,813 & 0\\
$[3]^2$ & 387\,420\,489 & 418\,297 & 0\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\Needspace{.49\textheight}
\section*{Acknowledgments}
This work was supported by JST BOOST, Japan Grant Number JPMJBS2406.

OpenAI's Codex developed the algorithm and proofs, wrote and ran the
verification code, prepared the figures, and drafted and revised the
paper. Anthropic's Claude provided feedback on the main proof,
constants, related work, and exposition.

\begingroup
\small
\interlinepenalty=10000

\endgroup

\end{document}